\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\ifdefined\pdfglyphtounicode
\pdfglyphtounicode{Eth}{0110}
\AddToHook{cmd/ttfamily/after}{\pdfnoligatures\font}
\fi
\usepackage[left=23mm,right=23mm,top=24mm,bottom=23mm,headheight=16pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,booktabs,xcolor,graphicx,hyperref}
\definecolor{sea}{HTML}{00665E}\definecolor{ink}{HTML}{132E44}
\definecolor{pale}{HTML}{E8F4F0}\definecolor{grey}{HTML}{516372}
\hypersetup{pdftitle={Eleven overlap patterns for twelve messages},pdfsubject={Weighted partner overlaps for four fixed measurements},pdfauthor={Noah Erlwein}}
\newcommand{\Hh}{\mathbb H}\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}\newcommand{\Rea}{\operatorname{Re}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\head}[2]{{\color{sea}\sffamily\bfseries\small #1}\par{\color{ink}\sffamily\bfseries\LARGE #2}\par\smallskip}
\newcommand{\sub}[1]{\par\smallskip{\color{sea}\sffamily\bfseries #1}\par\nobreak}
\newcommand{\panel}[1]{\par\smallskip\begingroup\setlength{\fboxsep}{9pt}\colorbox{pale}{\parbox{\dimexpr\linewidth-18pt\relax}{#1}}\endgroup\par\smallskip}

\newcommand{\Thin}{\setlength{\parskip}{4.2pt}\linespread{1.012}\selectfont}

\newcommand{\jump}[2]{\href{#1}{\textcolor{sea}{#2}}}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea}
\makeatletter
\def\ps@companion{\def\@oddhead{\color{grey}\sffamily\footnotesize ELEVEN OVERLAP PATTERNS\hfill NOAH ERLWEIN}\def\@oddfoot{\color{grey}\sffamily\footnotesize 26 DECEMBER 2026\hfill COMPANION PAPER\quad\textcolor{sea}{/}\quad\thepage}\let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother

\newcommand{\tight}{\Thin\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}}
\begin{document}
{
\begin{flushleft}
{\sffamily\small\bfseries\color{sea} QUANTUM INFORMATION\quad / \quad COMPANION TO TWO IS THE LIMIT}\par
\vspace{5pt}
{\sffamily\bfseries\fontsize{29}{33}\selectfont\color{ink}Eleven overlap patterns\\for twelve messages\par}
\vspace{4pt}
{\large Noah Erlwein}\par
\end{flushleft}
\sub{Twelve messages that all look alike}
You send one of twelve messages. Your friend has a reader that tells them
apart perfectly. I have a box with four buttons. I press one and a number
from one to six lights up.

Give me as many fresh copies as I like. Whichever message you chose,
every button gives me the odds of a fair die. Your friend can read the
message every time. My box tells me nothing about it.

Now two people show us different designs that both work. Could we turn
one into the other, a little at a time, without ever spoiling either promise?

\sub{Give each message a partner}
Think of each message as an arrow. A symmetry of the box pairs each
arrow with a perpendicular one that looks the same to all four tests.
From the known design, prepare
the partner of message 1 and try your friend's reader. How often does
it say 2? How often does it say 3? Write the twelve probabilities in a row.
Repeat for every message. The rows make a picture. Renaming a message
moves its row and column together.

\sub{Try the first row on the next page}
In the top left picture, the reader says 2 or 3 with probability $1/3$
each. It says 4, 5 or 6 with probability $1/9$ each. Those are the only five
possible answers. Every row in that picture has five. In the picture
beside it, the first row alone has at least seven. Renaming the messages
can never hide that difference.

\panel{\textbf{There are eleven pictures.} Two designs have the same picture
exactly when we can apply a symmetry of the four tests and then turn one
design continuously into the other. At every step the matching reader
works perfectly and my four buttons still give fair odds.}

Sometimes we really do need to turn a dial. In the design called A4,
$10^\circ$, $80^\circ$ and $35^\circ$ give the same picture. The first two are
each $10^\circ$ from a quarter-turn mark, so a symmetry takes one straight
to the other. To reach $35^\circ$ we have to move the dial. Page 13 shows why.

\sub{Abstract}
For the four fixed measurements of \emph{Two Is the Limit} with rank-two outcomes on $\C^{12}$, we
classify all orthonormal message bases giving uniform odds. Given its quaternionic catalogue, the unordered line codes form 88
isolated points, four circles and two six-dimensional tori. Test symmetries
reduce these 94 components to eleven, distinguished exactly by the
partner probabilities. Nine are points, one is an interval and one is a
six-torus modulo 16 maps, or 32 with antiunitaries. We give the exact
angle identifications, including at points with extra symmetry.
\par}

\newpage
{
\head{01\quad THE MAP}{All eleven patterns on one scale}
Read across any row. Darker squares mean a more likely answer when a
partner goes through the reader. Each row adds to one before rounding.
\begin{center}
\includegraphics[width=.975\linewidth]{plate.pdf}
\end{center}
{\small\textbf{Figure 1.} One row and column per message. Circle has two groups
of six. A4 has one connected group. The other nine panels are rigid for fixed
planes. Labels A, B and C name the construction and the
number is the seed in Table 2. Isolated parents are ordered by box index,
Circle by group, sign and phase. Pale grey means zero at the precision of
\texttt{weights.csv}. The smallest nonzero entry shown is $0.006010$.
The file gives all 66 unordered pairs per panel in millionths.}
\par}

\newpage
{
\head{02\quad SETTING AND THEOREM}{What is being classified?}
\Thin
Index the six blocks by $r=0,1,2$ and $k=0,1$. Use right quaternionic
vectors, $\ip{x}{y}=\sum\bar x_{rk}y_{rk}$, $i^2=j^2=-1$ and $ij=-ji$.
For complex $a,b$, replace each quaternion by the block
\[
 M(a+bj)=\begin{pmatrix}a&b\\-\bar b&\bar a\end{pmatrix},
 \qquad J(a,b)=(-\bar b,\bar a)
\]
where $J$ acts on complex coordinate pairs. Each quaternionic column $x$
gives the rank-two projector $M(xx^*)$ on $\C^{12}$ for $\|x\|=1$.
Call its range a \emph{parent plane}.
For every unit message $v$ in that plane, $v,Jv$ span it.
The first test uses the six coordinate columns. The other three, indexed
by $d=0,1,2$, use the columns
\[
 x_{r,\bullet}=\frac{\omega^{dr^2+nr}}{\sqrt6}(1,\epsilon a_d),\quad
 \omega=e^{2\pi i/3},\quad (a_0,a_1,a_2)=(1,i,j),\quad
 n=0,1,2,\quad \epsilon=\pm1 .
\]
Uniform means probability $1/6$ for each outcome of each test. Only these
four tests are constrained. The receiver may use the full message basis. The partner experiment on
page 1 uses known preparations. It requires no physical implementation of
an antiunitary transformation on an unknown input.

\sub{Which planes can contain a message?}
We use the catalogue and bounds of \emph{Two Is the Limit} [1, \S\S3--8].
It lists 384 isolated uniform quaternionic rays in disjoint boxes and eight
disjoint circles. The raw coordinates of an isolated ray have first entry
one after phase fixing. For a circle label $(m,\ell,s)\in\{0,1\}^2\times
\{1,-1\}$ and $|u|=1$ put $f=i^m$, $w=-f^2\omega^{2(1-\ell)}$ and
$h=(f,u,w\bar u)$. With componentwise multiplication $\odot$, its two
raw columns are $(A+Bj,C-Aj)$, where
\[
\begin{aligned}
 A&=h\odot(0,si/\sqrt2,si/\sqrt2),\\
 B&=i^{-\ell}h\odot(1,i/\sqrt2,-i/\sqrt2),\\
 C&=i^\ell h\odot(1,-i/\sqrt2,i/\sqrt2).
\end{aligned}
\]
Divide raw columns by $\sqrt6$. We use the overlap bounds of [1, \S8]
and the second construction and its rephasing [1, Theorem 6 and Corollary 6.1].

\panel{\textbf{Theorem 1.} Given the catalogue of [1], count message lines without labels or vector phases,
before identifying test symmetries. The full set of uniform orthogonal
twelve-message codes consists of 88 isolated codes, four circles of codes
on isolated parents, and two six-dimensional tori $(S^1)^6$.
Their matrices $p_{ij}=|\ip{v_i}{Jv_j}|^2$ for unit representatives have
eleven forms under simultaneous permutation of the indices.}
\par}

\newpage
{
\head{03\quad THREE NECESSARY CONDITIONS}{What a full set of messages forces}
We first eliminate the message directions from two necessary conditions.
One condition uses all twelve messages. The other only needs three.
\sub{A message determines a plane}
Perfect distinguishability gives orthogonal supports. Indeed a positive measurement
effect bounded by $I$ acts as identity on the support of its own message and zero on the others.
Twelve nonzero supports in twelve dimensions must all be lines. Write their
orthonormal representatives as $v_i$. On each coordinate block set
$J(a,b)=(-\bar b,\bar a)$. Then $J^2=-I$ and $J$ commutes with every test
projector. Any unit vector $v_i$ is the first column of a unique stack $V_i$ of
blocks of the form $M(a+bj)$, with
\[
 \qquad V_i=[v_i,Jv_i].
\]
The stack represents a unit $x_i\in\Hh^6$. Its quaternionic line is the parent
of the complex plane spanned by these columns. Test probabilities agree by
$M(q)^*M(q)=|q|^2I_2$. Thus each parent is in the catalogue.

\sub{Balance of the projectors}
Let $P_i=x_i x_i^*$, $q_{ij}=|\ip{x_i}{x_j}|^2$. For $i\ne j$ this equals
$p_{ij}=|\ip{v_i}{Jv_j}|^2$, since the other component is zero.
On the diagonal $q_{ii}=1$ while $p_{ii}=0$. The two orthonormal bases
$(v_i)$ and $(Jv_i)$ give $\sum_i V_i V_i^*=2I_{12}$. Consequently
\[
 \sum_i P_i=2I_6,\qquad
 \sum_{i,j}q_{ij}=\Rea\tr\big[(\sum_iP_i)^2\big]=24. \tag{1}
\]
Real trace is cyclic, as can
also be seen from the complex representation.

\sub{A signed condition on each triangle}
For distinct indices, $V_i^*V_j$ has both diagonal entries zero. Three such
matrices multiply to another off-diagonal matrix. Taking half its trace gives
\[
 \tau(i,j,k)=\Rea\big(\ip{x_i}{x_j}\ip{x_j}{x_k}\ip{x_k}{x_i}\big)
          =\Rea\tr(P_iP_jP_k)=0. \tag{2}
\]
Equations (1) and (2) depend only on the planes. Changing a unit representative
by a right quaternionic phase preserves both. We use them only as necessary
conditions. Existence will follow from explicit codes.
\sub{What the receiver sees}
The probability of reading $j$ from the partner of $i$ is $p_{ji}=p_{ij}$
since $J$ is antiunitary with $J^2=-I$. Each row sums to one and its
diagonal entry vanishes. The weights alone forget the relative directions of quaternionic overlaps.
Equation (2) recovers a constraint on them through their ordered product.

\sub{How the proof divides}
With only circle parents, equality in (1) will force four equilateral
triangles of phases. For any isolated parents, (2) first gives a finite
list of possible subsets. A second application of (2), this time on closed
arcs and on whole circles, eliminates every way of filling a partial subset with circle parents.
It remains to construct the surviving bases and check the freedom to turn
inside each plane.
\par}

\newpage
{
\head{04\quad CIRCLE PARENTS}{Balance forces triangles of phases}
First suppose all twelve parents lie on circles. Repetitions are allowed.
A circle has label $(m,\ell,s)$, with $m,\ell=0,1$, $s=\pm1$, and a unit complex
phase $u$. Write $r=\bar u u'$ and $\omega=e^{2\pi i/3}$.

\sub{The cost of moving away from balance}
Squaring the overlap in [1, \S8] gives the following table.
For the last two lines order the arguments with $\ell=0$ first.
\begin{center}\small\textbf{Table 1.} Squared overlaps of two circle parents.\par
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}ll@{}}\toprule
Labels & $q_{ij}$, including the diagonal\\\midrule
Same $m,\ell,s$ & $(5+4\Rea r)/9$\\
Same $m,\ell$, opposite signs & $1/9$\\
Different $m$, same $\ell$ & $0$\\
Same $m$, different $\ell$ & $1/6+\Rea((1+\bar\omega)r)/9$\\
Different $m$, different $\ell$ & $1/6$\\\bottomrule
\end{tabular}
\end{center}
For a direct calculation write two entries as $a+bj$ and $c+dj$. Their
contribution to the inner product is
$(\bar a c+b\bar d)+(\bar a d-b\bar c)j$. Sum over the six raw entries,
divide by six and add the squared moduli of the two complex components.
In the last two rows the third row phase ratio is $\gamma\bar r$ with
$\gamma=\omega$ or $-\omega$, respectively. The checker expands both
unit phases as formal variables, using conjugation as inversion.

Write $n_{m\ell s}$ for the number on each circle and $S_{m\ell s}$ for the
sum of their phases. Let $n_{m\ell}$ and $T_{m\ell}$ be their respective sums over signs,
and write $N_\ell=\sum_m n_{m\ell}$. Summing the table over ordered pairs
and subtracting $(N_0+N_1)^2/6=24$ gives by (1)
\[
\begin{aligned}
0={}&\tfrac16\sum_\ell(n_{0\ell}-n_{1\ell})^2
 +\tfrac29\sum_{m,\ell}(n_{m\ell+}-n_{m\ell-})^2\\
 &+\tfrac49\sum_{m,\ell,s}|S_{m\ell s}|^2
 +\tfrac29\sum_m\Rea((1+\bar\omega)\bar T_{m0}T_{m1}).
\end{aligned}\tag{3}
\]
Since $|1+\bar\omega|=1$ and $2|T_{m0}T_{m1}|\le
\sum_\ell |T_{m\ell}|^2\le 2\sum_{\ell,s}|S_{m\ell s}|^2$, the second line
is at least $\tfrac29\sum |S_{m\ell s}|^2$. Thus every phase sum vanishes.
For each fixed $\ell$ all four counts equal $a_\ell=N_\ell/4$.

\sub{Why exactly three}
A single unit phase cannot sum to zero. So $a_0+a_1=3$ forces $(3,0)$
or $(0,3)$. Three unit phases summing to zero are equally spaced, since
$|u+u'|=1$ gives $\Rea(\bar u u')=-1/2$. The table gives precisely
the two-group pattern. This also excludes any repeated circle parent here.
There are two groups indexed by $m$. Within each, every message has two
links of weight $1/3$ and three of weight $1/9$. Four independent rotations place the phase triples. We recover the message lines on page 10.
\par}

\newpage
{
\head{05\quad CONSTRUCTION A}{Building twelve messages from one plane}
Use the raw complex coordinates $(x_{rk},y_{rk})$ of a vector in a uniform
plane. Here $r=0,1,2$ is read modulo three and $k=0,1$. Every block has
squared norm one. Divide the vector by $\sqrt6$ at the end. Every line in
the plane is uniform since for each test projector $E$ the cross term
$\ip{Ev}{JEv}$ is zero and the partner has the same probability.

\sub{Choose a direction on an ordinary sphere}
Write the vector as the raw frame times a unit coefficient $c\in\C^2$. We need
\[
              |x_{1k}|^2=|x_{2k}|^2\quad(k=0,1).             \tag{4}
\]
Each difference is $c^*H_kc$ for a traceless Hermitian $2\times2$ matrix,
since each first row of a raw block has norm one. A traceless Hermitian
expectation is a dot product with the Bloch vector
$(2\Rea(\bar c_1c_2),2\operatorname{Im}(\bar c_1c_2),|c_1|^2-|c_2|^2)$.
Choose a unit vector perpendicular to both coefficient vectors in $\R^3$.
This always works, including when either difference is identically zero.

\sub{Reflect, then change signs and phases}
Let $R$ reverse $r$, $D$ multiply block $k$ by $(-1)^k$, and let $F$ act on
block $r,k$ by $\operatorname{diag}(\omega^r,\omega^{-r})$. These operations
preserve uniformity by the test actions on page 7. For example, $F$
cycles the three values of $n$ within each noncoordinate setting.
The product $JR$ preserves uniformity as well. For $n=0,1,2$ and $b=0,1$ take
\[
                   F^n D^b v,\qquad F^n D^b JRv.              \tag{5}
\]
Indeed the Fourier characters of $F,D$ group entries into the six pairs
$(x_{rk},y_{-r,k})$. By (4) each pair has norm one. The partner in that
pair is $(-\bar y_{-r,k},\bar x_{rk})$. It is orthogonal and has the same norm.
So the two orbits are mutually orthogonal. Within either orbit the inner
product is $\tfrac16\sum_{r,k}\omega^{(n'-n)r}(-1)^{(b'-b)k}$, which
vanishes for distinct character labels.

\sub{Connection with a completion theorem}
In Sun's clock construction [2, Theorem 6.1, equations (6.1)--(6.4)] set
the block count to six and all phase factors to one. Label our pair by
$2r+3k\bmod 6$. Then $FD$ is the clock and $JR$ is the block partner up
to sign. Here (4) selects a suitable line in a prescribed plane, and the
four test symmetries keep the resulting basis uniform.

\panel{\textbf{A direct witness.} Choose the unique exact root in box 0,
with zero-based indexing. The panel A0 in Figure 1 uses its orbit
under $F,D,R$. The six $D$-paired overlaps vanish because the two columns
have equal total weight. The seventh smallest weight exceeds $0.009$ at the box centers,
with error below $10^{-7}$. Exactly six of the 66 weights vanish.}
\par}

\newpage
{
\head{06\quad CONSTRUCTIONS B AND C}{When the two columns trade places}
Let $K$ swap the two $k$ columns and $Z(x,y)=(x,-y)$ on each block.
For the next two constructions take the six transforms $F^n(DZ)^b$ of
each of two seeds. Now the six character pairs are $(x_{rk},y_{-r,1-k})$.
Again it suffices to check unit length and orthogonality within each pair.

\sub{B\quad A parent fixed by $ZKR$}
This involution anticommutes with $J$. In an invariant plane the two eigenlines
are interchanged by $J$, so choose a $+1$ eigenvector $v$. It satisfies
$x_{-r,1-k}=x_{rk}$ and $y_{-r,1-k}=-y_{rk}$. Use $v$ and $JZv$ as
seeds. Their paired entries are $(x_{rk},-y_{rk})$ and
$(\bar y_{rk},\bar x_{rk})$. They are orthogonal unit pairs. Since $ZKR$ fixes the plane, the parents
have orbit generators $F,D,Z$.

\sub{C\quad A parent fixed by $DZR$}
Choose a $+1$ eigenvector in the same way. After rephasing, its raw array is
\[
   v=\begin{pmatrix}1&0&0&z\\a&b&c&d\\a&-b&-c&d\end{pmatrix},
   \quad |z|=1,\quad |a|^2+|b|^2=|c|^2+|d|^2=1 .
\]
Take any unit $\lambda$ with $\Rea(\bar\lambda(ab+cd))=0$. Put
$u=(v+\lambda Jv)/\sqrt2$ and take $u,Ku$ as seeds. For each $r$ the
two rows of the following matrix give the pairs of $u$ at $k=0,1$.
Swapping rows gives the pairs of $Ku$. With $A_\pm=a\pm\lambda\bar b$ and
$C_\pm=c\pm\lambda\bar d$, these matrices for $r=0,1,2$ are
\[
 \frac1{\sqrt2}\begin{pmatrix}1&z\\-\lambda\bar z&\lambda\end{pmatrix},
 \quad\frac1{\sqrt2}\begin{pmatrix}A_-&-\lambda\bar C_-\\ C_-&\lambda\bar A_-\end{pmatrix},
 \quad\frac1{\sqrt2}\begin{pmatrix}A_+&\lambda\bar C_+\\ -C_+&\lambda\bar A_+\end{pmatrix}.
\]
For either sign the cross terms in $|A_\pm|^2+|C_\pm|^2$ add to
$\pm2\Rea(\bar\lambda(ab+cd))=0$. Thus the sum is two and all three
matrices are unitary, even if $ab+cd=0$. This gives the orbit
generated by $F,DZ,K$.

\sub{Why the operations preserve the four tests}
In quaternionic coordinates the three noncoordinate tests have columns
$\omega^{dr^2+nr}(1,\epsilon a_d)/\sqrt6$ with $(a_0,a_1,a_2)=(1,i,j)$.
$F,R,D$ shift $n$, negate $n$, or flip $\epsilon$, respectively.
$K$ exchanges columns and a right phase restores the first entry. $Z$ acts
on planes by left $i$ up to a scalar, changing the sign of $j$.
Each also permutes the coordinate projectors. In particular the apparently
different actions of $D$ and $DZ$ in A and B reflect the pairing rule.
For $DZ$ the second complex component receives one extra minus sign,
so it must be paired with a first component from the other column.
\par}

\newpage
{
\head{07\quad EXHAUSTION}{From millions of triples to 68 partial sets}
\sub{Remove repetitions}
If two messages have the same parent, they fill that plane. All other parents
must be perpendicular to it. The catalogue [1, \S8] gives an isolated--circle overlap
strictly above $3/40$ in modulus. Thus no mixed code can have a repeated
parent. In an isolated code any repeated parent has at most six possible
neighbors (the outer graph has 816 candidate edges and maximum degree six). Even
a second doubled parent would require a triangle with any further parent.
There are no such triangles. Ten other distinct parents cannot fit.
Here an edge means a raw center overlap of modulus at most $10^{-6}$.
This graph contains every exact zero by the error bound below.

\sub{Keep every possible isolated subset}
The root boxes use raw entries of norm one, with component radius $10^{-9}$.
The error per quaternion is at most $2\cdot10^{-9}$. Each normalized inner
product at the centers has error at most $4\cdot10^{-9}+4\cdot10^{-18}$.
Thus $10^{-7}$ safely bounds the error in a product of three by telescoping.
Of $\binom{384}{3}=9{,}363{,}584$ triples, 321,536 can pass (2) at this tolerance.

Starting with the empty list, append larger indices only. Keep a new index if
every triangle with two earlier indices passed. Record subsets at \emph{every}
size up to twelve. Only the triangle condition prunes descendants.
A subset failing balance can still acquire further isolated indices.

\sub{Test balance without knowing the remaining phases}
For one circle put $P(u)=xx^*$. This projector is affine in $\cos\theta,\sin\theta$
for $u=e^{i\theta}$. Indeed its real trace Gram kernel is
$5/9+(4/9)\cos(\theta-\phi)$ by page 5. This is the Gram kernel of
$(\sqrt5,2\cos\theta,2\sin\theta)/3$. Equal Gram kernels give a linear
isometry of the spans, since every finite combination has the same squared
norm on both sides.

Apply the 16 explicit linear forms in \texttt{tests()} to the 60 real upper
off-diagonal coordinates of $6P$. Each has sum of absolute coefficients
at most 18. The four quarter turns on each circle give values bounded by
$10^{-9}$ at rounded samples and $10^{-7}$ after error allowance (page 11).
The constant, cosine and sine coefficients thus have modulus at most $10^{-7}$
each. Since (1) has zero off-diagonal part, the absolute value of the sum over isolated
centers must be at most $12\cdot10^{-6}$ for each form. Indeed a circle
costs at most $3\cdot10^{-7}$, and the error of each isolated contribution
is at most $18(4\cdot10^{-9}+4\cdot10^{-18})$.

This leaves 36 subsets of size four, 8 of size six, 24 of size eight and 48 of
size twelve. The tests give necessary conditions only. Their choice affects
the work, never the validity of an exclusion.
\par}

\newpage
{
\head{08\quad FINITE CERTIFICATES}{Closing the arcs and identifying the orbits}
\tight
\sub{Two checks that exclude every mixed code}
For each of the 68 proper subsets and eight circles take two isolated indices
$i,j$. Equation (2) requires $f(u)=\Rea\tr(P_iP_jP(u))=0$. Let $a,b,c,d$
be its values at $1,i_{\C},-1,-i_{\C}$ with $i_{\C}=\sqrt{-1}$. By affinity,
\[
 2f(e^{i\theta})=A+B\cos\theta+C\sin\theta,\qquad
 (A,B,C)=(a+c,a-c,b-d).
\]
In 528 cases a single pair has $|A|-\sqrt{B^2+C^2}>10^{-5}$ at the centers.
In the other 16 the sum or difference of two rows clears $2\cdot10^{-5}$.
Each row contributes error at most $6\cdot10^{-7}$. Thus some required
equality fails at every phase in all 544 cases.

Separately, cycle $a,b,c,d$ to start at $i_{\C}^k$. Put
$u=i_{\C}^k(1+i_{\C}t)/(1-i_{\C}t)$, $0\le t\le1$.
Then $(1+t^2)f(u)=a+(b-d)t+ct^2$. Its doubled Bernstein coefficients are
$2a,2a+b-d,2(a+b-d+c)$. On each of 2,176 closed arcs some pair gives one
strict sign throughout this list, allowing $8\cdot10^{-7}$ for error.
The Bernstein basis is nonnegative and sums to one, so no arc admits a solution.

\sub{Ten representative sets of isolated parents}
Table 2 uses zero-based box indices. The exact matrix for any row is given
by its orbit of twelve parents and $p_{ij}=|\ip{x_i}{x_j}|^2$ for $i\ne j$.
The sizes count sets of planes reached by the test symmetries, including the
extra symmetry below. The 48 sets obtained are distinct and match the full
surviving list exactly.

\begin{center}{\small\textbf{Table 2.} Orbit representatives for the ten isolated patterns.}\par\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lllr@{}}\toprule
Construction & Parent generators & Seed indices & Sets per seed\\\midrule
A & $F,D,R$ & $0,\ 10$ & 8\\
A & $F,D,R$ & $1,\ 3,\ 4,\ 40$ & 4\\
B & $F,D,Z$ & $1,\ 238,\ 202$ & 4\\
C & $F,DZ,K$ & $107$ & 4\\\bottomrule
\end{tabular}\end{center}
The symmetry $B$ (called $H$ in the anchor check) acts on the left by
$\omega^{r^2}i^k L$ with $L=(1-i)j/\sqrt2$. Conjugation by $L$ sends
$i\mapsto-i$ and $j\mapsto-ij$. After removing the right phase $L$, the
test labels become $(1-d,-n,\epsilon)$ modulo three in the first two
entries. The coordinate test is preserved.

The checker closes each representative under all six symmetries and sorts
the 66 weights of each representative and the circle case. In every one of the
55 comparisons some sorted entries differ by more than $0.0026$ at the
centers, far above the $10^{-7}$ per-entry error. Sorting preserves a uniform
error bound. Thus all eleven patterns are distinct.
Sorting separates the patterns. Within each orbit the actual permutations
identify the weights in their original positions.
\par}

\newpage
{
\head{09\quad RECOVERING THE LINES}{Which messages can still turn?}\tight
\sub{Nine patterns with no continuous choice}
In a fixed parent frame a chosen complex line determines its neighbor across
a nonzero link. Indeed $V_j^*V_i$ is a nonzero scalar times a unitary, so its
image of the chosen line has a unique perpendicular. Every isolated
representative has a connected graph using only center weights above $10^{-5}$.

At the first plane in sorted order consider
$Q_{jk}=\ip{x_i}{x_j}\ip{x_j}{x_k}\ip{x_k}{x_i}$ for distinct $i,j,k$.
The chosen coefficient $c$ satisfies $c^*M(Q_{jk})c=0$ by the same
off-diagonal product as in (2), now in the chosen frames. For
$Q=a+bi+c'j+dij$, $M(Q)=aI+i(d\sigma_x+c'\sigma_y+b\sigma_z)$.
Here $\sigma_x,\sigma_y,\sigma_z$ are the Pauli matrices. Thus the Bloch vector is perpendicular to every such three-vector.
For every row except A with seed 4, a two-coordinate minor of two such
vectors exceeds $10^{-6}$ in absolute value at the centers. Its error is at
most $4\cdot10^{-7}+2\cdot10^{-14}$. There are at most two antipodal
directions, since two independent normals cut out a line through the
origin of the Bloch sphere. Both occur by the construction and simultaneous application of
$J$. Connectivity propagates the choice to the entire code.

\sub{The two flexible cases}
The example of [1, Theorem 6] attains 24 zero pairs. All nine rigid types have at least
43 strictly positive weights, and the circle case has exactly 36 zeros.
Thus the remaining type A with seed 4 is the one-angle example by [1, Corollary 6.1]
and symmetry. In the circle case opposite signs at fixed $m$ have overlap block
$I/3$. This forces a common coefficient line for each sign and perpendicular
lines between signs. Within each equilateral triple, distinct members have overlap blocks
proportional to $i\sigma_x$ for $\ell=0$ and $i\sigma_y$ for $\ell=1$ by
[1, \S8]. The line must lie on the corresponding Bloch equator.
Each equator works, independently for each $m$.

\sub{Counting every code}
For A4 take $\Rea d'>0$ in [1, p.~14] and the rephased vectors $u_i$ of
[1, p.~17]. Use $\cos\theta\,u_i+\sin\theta\,Ju_i$ with one $\theta$ modulo $\pi$.
The four sets in this orbit each give a circle. The remaining 44 isolated
sets give $44\cdot2=88$ individual codes. A line determines its parent, so
different sets cannot duplicate the same code.

For the circle parents choose $\ell$ and record the four phase cubes
$u_{m,s}^3$. Each specifies an unordered triple without choosing its first
member. For each $m$ choose the positive sign's coefficient line on its Bloch
equator. The negative sign uses its perpendicular. Indeed for a unit coefficient $c$
the remaining same-sign orthogonality equation reduces to
$c^*\sigma_x c=0$ or $c^*\sigma_y c=0$. Its perpendicular satisfies
the same equation. These six circle parameters
are independent. Each line determines its parent, hence its label. In the
raw frame on page 3 the first block is $W=M(f i^{-\ell}j)$, independent of
$u,s$. If $Q$ projects onto the message, $6W^*Q_{00}W$ is its coefficient
projector. Thus even coincident triples retain their separate angles.
Choosing cube roots locally gives continuity. Changing a root permutes the
triple. The parametrization is a continuous bijection from a compact
disjoint union to a Hausdorff space, hence a homeomorphism. This proves Theorem 1.
\par}

\newpage
{
\head{10\quad EQUIVALENCE AND ERROR BOUNDS}{What changes under a symmetry?}
\Thin
\sub{Why the partner weights survive relabeling of the tests}
For an ordered list of mutually unbiased bases, Te'eni and Cohen
[9, Theorem 4] compare extensions using the stabilizer of the list.
Here we allow whole tests to trade places.
A symmetry is a unitary or antiunitary permuting the 24 outcome projectors.
Orthogonality recovers the tests. A complex-linear map commuting with
all outcomes is block diagonal by the coordinate test.
The all-ones outcome $(d,n,\epsilon)=(0,0,+1)$ makes all six blocks equal.
The outcomes $(0,1,+1)$ and $(2,0,+1)$ then force the common block to
commute with $M(\omega)$ and $M(j)$. The first makes it diagonal and the
second makes its diagonal entries equal.

Thus $UJU^{-1}J^{-1}$ is a scalar for every symmetry $U$, since it is
complex-linear and commutes with all outcomes. Its modulus is one. This
proves invariance of $p$. Modulo scalar phases, unitaries act faithfully
on outcomes. The extended kernel is exactly $\{1,[J]\}$ since multiplying
an antiunitary by $J$ gives a unitary and $J$ fixes all outcomes.
The group is finite, so infinitely many inequivalent codes remain.

\sub{One unitary orbit for each rigid pattern}
The two rigid choices on the same planes are related by a unitary symmetry.
In A, $R$ takes the seeds $v,JRv$ to $Rv,Jv$, the partners in reverse
order up to sign. It inverts $F$ and commutes with $D$. In B, $Z$ takes
$v,JZv$ to $Zv,-Jv$ and commutes with $F,DZ$. In C, set $T=DZR$. Then
\[
 Tu=(v-\lambda Jv)/\sqrt2=-\lambda Ju,\quad TK=-KT,\quad
 TFT^{-1}=F^{-1},\quad T(DZ)T^{-1}=DZ .
\]
In each case the whole set of lines goes to its partners. Overall signs
have no effect on complex lines. In C, $R$ alone also works because
$R=(DZ)T$ and $DZ$ preserves the code and its partner set. Transport by
the symmetries in Table 2 gives one unitary orbit for each rigid pattern.

\sub{What if we already know both codes?}
King, Mixon and Waldron [11, Lemma 11] give a general test we can use.
For each code, append its twelve line projectors to the 24 test projectors.
Every entry of this tuple is self-adjoint, even though the ranks differ.
For each allowed relabeling, check that the same words give bases of the
two generated unital algebras and compare the traces in their lemma.
This decides simultaneous unitary conjugacy. Conjugating one entire
tuple first tests the antiunitary case.

That comparison starts with two codes in hand. We also need to find all
codes and decide which can be joined while the four tests stay fair.
Theorem 2 answers the second question using only the partner probabilities.

\sub{Why rounding cannot change the finite decisions}
The integer scale is $10^{14}$. Square roots and fixed-point products round
down. At a quarter turn the raw quaternion error is below $10^{-12}$, hence
the raw projector entry error is below $3\cdot10^{-12}$ by the product
inequality. For symmetry images, at most three products need rounding,
including right phase fixing. Multiplication by $i$ is an exact signed
permutation. Each unit factor and each rounding contribute less than
$10^{-12}$. Including the box errors, the normalized image differs from
the corresponding center by less than $10^{-6}$ in maximum norm.
An invertible symmetry takes isolated points to isolated points. The
centers are separated by more than $0.1$, making the matched index unique.
\par}

\newpage
{
\head{11\quad THE SYMMETRY THEOREM}{When can one design turn into another?}
\tight
\panel{\textbf{Theorem 2.} For the codes of Theorem 1, two designs have the
same weighted pattern if and only if a single unitary symmetry of the four
tests, followed by a continuous path through valid codes, takes one to the other.
The quotient has exactly eleven connected components. The same statements
hold if antiunitaries are allowed.}

\sub{From 94 components to eleven}
Represent each line by its rank-one orthogonal projector. Measure distance by
$\|Q-Q'\|_{\rm op}=\sqrt{1-|\ip{v}{v'}|^2}$ for unit representatives.
For two sets of lines take the Hausdorff distance. In each direction find
each line's nearest neighbor in the other set, then take the largest of
these distances. Theorem 1 gives $88+4+2=94$ disjoint compact,
path-connected pieces.

The nine rigid patterns are single unitary orbits by page 11. For A4,
Table 2 lets us carry either set of parents to the other by a symmetry.
The two codes now lie on one circle. For Circle, the extra unitary $B$ on
page 9 acts on parent labels by
\[
 (m,\ell,s,u)\longmapsto(m,1-\ell,s,-(-1)^m\omega\bar u)
\]
as verified on page 15. It exchanges the tori. Once on the same torus we
can turn the six phases continuously. In each case the converse follows
because the sorted list of 66 weights varies continuously, takes just
eleven distinct values and is invariant under symmetries. It descends to the
quotient and separates the eleven path-connected images. \hfill$\square$

\sub{How far apart are the original components?}
\textbf{Proposition 3.} Codes in different components before quotienting
are more than $1/4$ apart in this metric. Indeed squared line overlap
is bounded by parent weight $q$, since the two-frame overlap is a scalar
times a unitary. On distinct isolated parents \texttt{separation.py} gives
$q<15/16$. Between the tori Table 1 gives $q\le5/18$.

For raw circle entries write $y_{r1}=a_r y_{r0}$ with
$(a_0,a_1,a_2)=(-f^2j,-si^\ell,si^\ell)$. For a raw isolated $x$,
Cauchy--Schwarz and the 3,072 checked comparisons give
\[
 q\le \tfrac1{12}\sum_r|x_{r0}+\bar a_r x_{r1}|^2<5/6 .
\]
At raw error $\delta=2\cdot10^{-9}$ the two computed bounds cost at most
$(2\delta+\delta^2)(2+2\delta+\delta^2)$ and $2\delta(4+2\delta)/4$,
both below $10^{-8}$. If the parent sets differ, take an unmatched parent.
On the same rigid set the two choices there are perpendicular, and every
other parent satisfies the isolated bound. Thus the distance exceeds $1/4$.
Compactness of the finitely many pieces makes this strict gap uniform.
\par}

\newpage
{
\head{12\quad A COMPLETE LIST OF SYMMETRIES}{How much can a symmetry alone do?}
\tight
\textbf{Proposition 4.} Up to scalar phase, the quartet has 96 unitary
symmetries generated by $F,D,Z,K,R,B$. Including antiunitaries gives 192.

\sub{Four outcomes determine the permutation}
Number outcomes from zero in coordinate order $(r,k)$, then $(d,n,\epsilon)$
with positive sign first. For each prefix of $(0,3,6,20)$ tag each $x$ with
the list of $\tfrac12\tr(E_{i_1}\cdots E_{i_j}E_x)$, using one to three distinct
prefix anchors in orderings with $i_1$ preceding $i_j$ when $j>1$.
Here $E$ denotes a complex test projector. These traces are real by the
quaternionic representation, so reversal gives the same value by cyclicity.

The tags are real parts of cyclic overlap products in
$\mathbb Z[1/6,\sqrt3]$. Reduce modulo 13 with $\sqrt3\mapsto4$.
Extend distinct anchor images one at a time, preserving the multiset
of all 24 tags. True symmetries survive. The counts in \texttt{anchors.py}
are $24,120,432,96$. The final tags are distinct, so each surviving
tuple permits at most one permutation. For the general test see [11, Lemma 11].

Conversely $F,R$ give $S_3$ on $n$. For $d=0,1,2$ the sign flips of
$D,Z,K$ have independent masks $111,001,011$. This gives $6\cdot8=48$
actions fixing $d$. Composing with $B$, which exchanges $d=0,1$, gives
48 more. The kernel on page 11 gives the two orders. \hfill$\square$

\sub{A4 folds to a single interval}
\textbf{Theorem 5.} Transport both A4 sets to the reference on page 10.
Two codes are equivalent exactly when $\min_{n\in\mathbb Z}|\theta-n\pi/2|$
agrees. The quotient is $[0,\pi/4]$ under either convention.

The projective unitary stabilizer has order $96/4=24$, attained by $F,R,D,Z$.
On the original vectors of [1, p.~14], $F$ advances $n$ and $D$ flips $h$.
The seed satisfies $Rv=F^2DZv$. With $S=JZ$ this gives
\[
 Zv_{\sigma,h,n}=-Jv_{1-\sigma,h,n},\qquad
 Rv_{\sigma,h,n}=(-1)^{1+\sigma}Jv_{1-\sigma,-h,2-n}.
\]
Write $u_i=p_i v_i$ as in [1, p.~17]. If $Gv_i=\pm Jv_k$ then
$Gu_i=\pm p_i p_k Ju_k$. The products for $Z,R$ are imaginary and real,
respectively. For $D$ the ratio $p_i/p_k$ is imaginary. Among these
generators only $Z$ anticommutes with $J$, so its second column is
$-J$ applied to its first. Thus on $\C(\cos\theta\,u_i+\sin\theta\,Ju_i)$
the angles modulo $\pi$ become
\[
 F:\theta,\qquad D:-\theta,\qquad R,Z,J:\theta+\pi/2 .
\]
The check in \texttt{check\_a4.py} covers both columns of all 60 images.
The interval meets each orbit once, independently of transport.
Its continuous bijection onto the Hausdorff quotient is a homeomorphism.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(415,78)
\color{ink}
\put(28,35){\rule{360pt}{1pt}}
\color{sea}\put(28,34){\rule{40pt}{3pt}}
\put(348,34){\rule{40pt}{3pt}}
\put(28,29){\rule{1pt}{12pt}}\put(208,29){\rule{1pt}{12pt}}\put(388,29){\rule{1pt}{12pt}}
\put(65,32){\rule{6pt}{6pt}}\put(345,32){\rule{6pt}{6pt}}
\put(68,50){\makebox(0,0){\sffamily\bfseries $10^\circ$}}
\put(348,50){\makebox(0,0){\sffamily\bfseries $80^\circ$}}
\put(208,70){\makebox(0,0){\sffamily\small equal distances in green}}
\color{ink}\put(165,32){\rule{6pt}{6pt}}
\put(168,50){\makebox(0,0){\sffamily $35^\circ$}}
\color{ink}
\put(28,14){\makebox(0,0){$0^\circ$}}\put(208,14){\makebox(0,0){$45^\circ$}}
\put(388,14){\makebox(0,0){$90^\circ$}}
\end{picture}
\end{center}

At $10^\circ$ and $80^\circ$ the designs are equivalent. At $35^\circ$ the
pattern is unchanged, but no test symmetry takes it to the $10^\circ$ design.
\par}

\newpage
{
\tight\head{13\quad CIRCLE PARENTS}{A finite comparison of six continuous phases}
There are two branches $\ell=0,1$. Write $m=0,1$ for the group and
$s=+1,-1$ for the sign. At each $(m,s)$ the three parent phases are
$u_{ms},\omega u_{ms},\omega^2u_{ms}$. The cube removes the choice of
first point. In the raw frame on page 3, the coefficient line on the
positive triple is represented by
\[
 c_\ell(\theta_m)=(\cos\theta_m,i^{1-\ell}\sin\theta_m)^t .
\]
The negative triple uses $\theta_m+\pi/2$. The two $\theta_m$ are taken
modulo $\pi$. No choice of a representative unit vector is part of the code.

\sub{Put the two branches into the same coordinates}
Write $\mathcal C z=\bar z$. Set
\[
 A_{ms}=\mathcal C^\ell\big((-1)^\ell i^m u_{ms}^3\big),
 \qquad T_m=(-1)^\ell e^{2i\theta_m}.
\]
These are normalized coordinates after applying $B^\ell$ to get to branch
zero. They retain all six continuous parameters. To reconstruct a raw code
also retain its original branch label.

\panel{\textbf{Theorem 6.} Two codes on circle parents are equivalent if and only if the
following equations hold simultaneously for all $m,s$ for one common choice
of bits $x,b,q,r$.
\[
 \begin{aligned}
 A'_{m\oplus x,\,(-1)^b s}&=(-1)^q\mathcal C^r A_{ms},\\
 T'_{m\oplus x}&=(-1)^{b+q+j}\mathcal C^{b+r}T_m .
 \end{aligned}
\]
Use $j=0$ for unitary equivalence, $j=1$ for an antiunitary witness.
Allow either under the extended convention. Here $\oplus$ means addition
modulo two. The bits must work for the whole code.}

\sub{How to read the rule}
Choose whether to exchange the two groups. If you exchange them, the two
line angles move with their groups. A sign exchange must apply to both rows.
The common choices $q,r$ control negation and conjugation. Comparing each
coordinate separately could accept a combination that no symmetry realizes.

\sub{Why the moves suffice}
On branch zero the following operations commute on the parameters.
Products of operators in the table act right to left.
\begin{center}\small
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}clll@{}}\toprule
Bit & Operator & Changes to parent data & Changes to line data\\\midrule
$x$ & $Z$ & Swap the two rows & Swap the two entries\\
$b$ & $DZ$ & Swap sign columns & Negative conjugation\\
$q$ & $KZ$ & Negate all four entries & Negation\\
$r$ & $RDZ$ & Conjugate all entries & Conjugation\\
$j$ & $J$ & None & Negation\\\bottomrule
\end{tabular}
\end{center}
Let $g$ be the product selected by the bits. Then $(B^{\ell'})^{-1}gB^\ell$
maps the source code to the target. Since $B^2=-I$, its inverse $B^{-1}$
acts on lines as $B$ does. The helper \texttt{witness\_word} lists operators
in execution order.
\par}

\newpage
{
\tight\head{14\quad PROOF AND EXAMPLES}{Why there are no hidden angle changes}
For the raw coordinates let $d=(-1)^m$, $w=-d\omega^{2(1-\ell)}$,
$u=u_{ms}$ and $\theta=\theta_m$. The output angle in the last column
is the positive line's parameter, even when the signs exchange. These are
images of the old labels, before normalizing the branch.
\begin{center}\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}cccccc@{}}\toprule
Action & $m'$ & $\ell'$ & $s'$ & $u'$ & $\theta'_{m'}\pmod\pi$\\\midrule
$F$ & $m$ & $\ell$ & $s$ & $\omega u$ & $\theta$\\
$D$ & $1-m$ & $\ell$ & $-s$ & $id u$ & $\pi/2-\theta$\\
$Z$ & $1-m$ & $\ell$ & $s$ & $id u$ & $\theta$\\
$K$ & $1-m$ & $\ell$ & $(-1)^\ell s$ & $-id u$ &
$\theta+\pi/2$ if $\ell=0$, otherwise $-\theta$\\
$R$ & $m$ & $\ell$ & $-s$ & $-w\bar u$ & $\theta+\pi/2$\\
$B$ & $m$ & $1-\ell$ & $s$ & $-d\omega\bar u$ & $\theta+\pi/2$\\
$J$ & $m$ & $\ell$ & $s$ & $u$ & $\theta+\pi/2$\\\bottomrule
\end{tabular}
\end{center}
\sub{Checking the action}
At $\ell=0$ the stabilizer has order $96/2=48$, attained by $F,R,D,Z,K$.
Up to scalars their first blocks act on the coefficients by
$I,I,\operatorname{diag}(1,-1),I,X$, respectively, with $X$ exchanging entries.
For $R,D$ take the perpendicular line since the signs exchange.

For either branch, apply each map to the blocks
$M(a+bj)c=(ac_1+bc_2,-\bar b c_1+\bar a c_2)^t$ using $c_\ell(\theta)$,
shifted for negative sign. Compare with the new labels. Each raw vector
has squared norm six. Their squared inner product is 36 as a Laurent
identity in $u,e^{i\theta}$, proving equality of lines. The checker verifies
all 56 cases in $\mathbb Q[\zeta_{24}]$, where $\zeta_{24}^8-\zeta_{24}^4+1=0$.
Each $u'$ formula maps a phase triple to a phase triple.

Substitution into $A,T$ makes $B$ the identity on normalized data while
it changes the branch. $F$ acts trivially. $Z,D,R,J$ act by the moves on
page 14 or their products. $K$ acts by $x,q$ together on branch zero
and by $x,b,q$ together on branch one. The moves form a closed group
of signed permutations, since their bits add modulo two. Proposition 4 therefore proves necessity. The checker also closes the
induced action for each ordered choice of branches. For the unitary comparison
there are $2^4=16$ bit strings. Including $J$ gives $2^5=32$.
Neither count assumes that the action is free.

\sub{Three exact examples}
Choose normalized $A$ with arguments $2\pi(1,2,3,4)/29$ in row order
$(0,+),(0,-),(1,+),(1,-)$ and $T=(e^{40^\circ i},e^{60^\circ i})$.
The four distinct $A$ entries lie in the open first quadrant. Only identity
bits on $A$ fix this array. Swapping just the two $T$ entries fails even
with $J$. Swapping both rows of $A$ and both entries of $T$ works by $Z$.
Keeping $A$ and negating $T$ works by $J$ alone and has no unitary witness.

\sub{Comparing an actual pair}
The function \texttt{matches} in \texttt{angle\_rules.py} accepts a pair of
raw tuples. Give each branch bit, the four arguments of $u_{ms}$ in the order
above, and $\theta_0,\theta_1$, using rational turns. It returns the matching
bit strings, with \texttt{include\_anti=False} for unitaries alone. An empty
list rules out that equivalence. Rounded angles would require error bounds.
\par}

\newpage
{
\head{15\quad THE GEOMETRY OF THE QUOTIENT}{What survives when the dials line up?}
\sub{The answer in one table}
Write $\mathbb T^6=(S^1)^6$. Give the unordered message lines the metric
on page 12. With $G$ the unitary symmetries modulo phase and $G^+$ the
extended group, Theorems 1, 2, 5 and 6 give the following spaces.
\begin{center}\small\renewcommand{\arraystretch}{1.26}
\begin{tabular}{@{}llll@{}}\toprule
Pattern & Original codes & Modulo $G$ & Modulo $G^+$\\\midrule
Nine rigid & 88 points & 9 points & 9 points\\
A4 & 4 circles & $[0,\pi/4]$ & $[0,\pi/4]$\\
Circle & 2 copies of $\mathbb T^6$ & $\mathbb T^6/H_{16}$ & $\mathbb T^6/H_{32}$\\\bottomrule
\end{tabular}
\end{center}
Here $H_{16}$ and $H_{32}$ are the normalized moves of Theorem 6.
Different bit strings give distinct maps. On a general tuple of phases,
$A$ detects row and column exchanges, conjugation and the common sign.
Then $T$ detects the last bit. Restoring both branches therefore gives
32 or 64 copies of a generic code. Several moves can agree on a special code.
For instance if $A$ and $T$ have all entries one, conjugation fixes the tuple.
To compare any two codes we still test the same finite list. No division by a
phase difference or assumption about the orbit size is needed.

\sub{Why the quotient changes the geometry}
\textbf{Corollary 7.} The ordinary Euler characteristic of either torus
quotient is eight. In particular neither quotient is itself a six-torus.

Subdivide each circle at quarter turns. The signed permutations and
conjugations preserve the product subdivision. In its barycentric subdivision,
a simplex preserved as a set is fixed pointwise, since its vertices record a chain
of cells of distinct dimensions. Counting simplex orbits in alternating
degrees thus averages fixed-set Euler characteristics [12, eq.~(2)].

In turn coordinates a move is a signed permutation plus a translation.
A nonempty fixed set is a translate of the kernel of the linear part minus
the identity on the torus. Each linear part squares to $I$. Unless it is
$-I$, there is a $+1$ direction and the fixed set is a finite union of
positive-dimensional tori, with Euler characteristic zero. For $-I$ the bits
satisfy $x=b=0$ and $r=1$. Each of the two choices of $q$ and each
allowed $j$ gives $2^6$ fixed points. The averages are
\[
              \frac{2\cdot 64}{16}=\frac{4\cdot64}{32}=8 .
\]

\panel{\textbf{Two questions, two answers.} The picture tells us whether we
can move between designs while keeping the twelve messages readable and
the four tests fair, after a symmetry if needed. The angle rules tell us
whether a single symmetry already suffices.}
\par}

\newpage
{
\head{16\quad VERIFICATION}{How to check the classification}
\tight
\sub{What comes from the capacity paper}
The catalogue comes from [1, Theorem 1], the overlap bounds from
[1, \S8] and the rephased construction from [1, \S12]. Extract the
two archives separately. Use 64-bit Python 3.10 or later with assertions
enabled. The first command also requires C++17 and OpenMP.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
Main verification [1] & \texttt{python -B verify\_all.py --threads 6}\\
Companion checks & \texttt{python -B replay.py --main ZIP}
\end{tabular}
\end{center}
Replace \texttt{ZIP} with the path to \texttt{Two-Is-the-Limit-Verification.zip}.
This compares the archive digest, ordered centers and one-angle checker.
Omit \texttt{--main ZIP} for local checks alone. Both modes rely on [1]
for completeness.
\par{\footnotesize\texttt{Eleven-Patterns-Checks.zip}\quad
\jump{https://doi.org/10.5281/zenodo.25658723}{doi:10.5281/zenodo.25658723}\quad SHA-256\par
\texttt{42a4fc98c3e34aae08d0f772e63d51adcda60a2dc8ed1ff04b45b25a6a09d1fd}\par}
\begin{center}\small\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.265\linewidth}p{.70\linewidth}@{}}\toprule
Claim & Companion evidence\\\midrule
Theorem 1 & \texttt{circles.py} checks the phase algebra and (3).
\texttt{classify.py} checks the subsets, both exclusions, orbits and rigidity.
\texttt{weights.py} checks Figure 1.\\
Theorem 2 & \texttt{symmetries.py} checks the generators.
\texttt{torus.py} and \texttt{action.py} check the parameter recovery and branch exchange.\\
Propositions 3, 4 & \texttt{separation.py} checks 24 axis identities and the distances.
\texttt{anchors.py} bounds the group. \texttt{complex\_traces.py} checks it with complex matrices.\\
Theorems 5, 6 & \raggedright\texttt{check\_a4.py} and \texttt{check\_geometry.py} verify line actions.
\texttt{check\_angles.py} tests \texttt{angle\_rules.py} against those actions on rational turns.\tabularnewline
Corollary 7 & \texttt{moduli.py} counts fixed sets. \texttt{oriented.py} uses oriented cells for a second calculation.\\\bottomrule
\end{tabular}
\end{center}
\sub{Two independent calculations}
Keeping only traces of length at most three leaves 864 final anchor tuples.
The fourth traces reduce this to 96. Rank 23 modulo 37 on the 24 block
variables gives a lower bound in characteristic zero. The scalar solutions
then force the commutant to have dimension one.

For each torus quotient the alternating dimensions of invariant rational
chains give eight. Averaging is exact over the rationals and the subdivision
on page 16 identifies the resulting homology with quotient homology.
A cell stabilized with reversed orientation contributes no invariant chain.
Ignoring these signs gives 296 in both cases.

The inequalities, propagation, partner swaps, continuity and quotient
arguments also require the written proofs.
\sub{Contributions and AI assistance}
{\small I wrote the prompts and read the outputs. I spent more than a year
learning the mathematics and experimenting with different ways to understand
and explain the problem.

Claude (Opus 5.6) numerically identified 48 sets in ten patterns, nine
rigid, on 25 December 2026. A separate OpenAI Codex enumeration recovered
that count from the same catalogue. Opus also proposed the deformation
criterion. Codex assisted with the exact proofs, constructions, angle rules,
code, literature comparisons, drafting and revisions. These checks and AI reviews are internal.
Independent human review remains outstanding.\par}
\par}

\newpage
{
\head{17\quad RELATED WORK}{What does the classification add?}
\tight
Chan [5, Thms.~2.7, 9.5, 9.6 and \S10] finds at least eleven components
for five ordinary mutually unbiased bases in $\C^{12}$. A locally rigid
quartet leads to a space of completing bases modulo its stabilizer.
Five identified components have dimension six, four have dimension three
and two have dimension one. Problem 10.1 asks for the unrestricted classification.

Here the four fixed tests have rank-two outcomes. Our eleven components
are nine points, an interval and a six-dimensional torus modulo a finite
group. Pairing outcomes of four ordinary mutually unbiased bases cannot
give these tests. Undoing the pairing would refine even the triple $012$,
contrary to [1, Theorem 5]. The completions in [6] and the six-parameter family in [14] also use ordinary bases.

\sub{Which methods have precedents?}
The atlas [4, \S\S8--9] describes the isolated candidates and circles.
Construction A uses Sun's clock [2]. For block lifts and higher-rank
measurements see [3, Lemma 2.11] and [7, Theorem 7 and Appendix C].
Quaternionic symmetries appear in dimension two in [8]. For orbit methods and triple products see [9,13].
For cycle invariants see [10, \S5]. Euler averaging is classical [12].

\sub{What can we learn from one picture?}
The stabilizer method [9, Theorem 4] and the matrix test [11, Lemma 11]
address comparison of given objects (page 11). For our four tests,
Proposition 4 needs just four anchors and traces of length at most four.

Given [1], we determine every code for this quartet. Theorem 2 shows
that the partner probabilities decide exactly which designs a symmetry
and continuous motion can connect. Within either flexible family,
Theorems 5 and 6 decide when a symmetry alone suffices, even at points
with extra symmetry. Thus eleven counts connected components after
symmetry, while infinitely many distinct symmetry classes remain.
\sub{References}
{\footnotesize\raggedright\setlength{\parskip}{1.6pt}
[1] N. Erlwein, \emph{Two Is the Limit}, preprint (2026), Theorem 1.
\jump{https://doi.org/10.5281/zenodo.25658740}{doi:10.5281/zenodo.25658740}.\par
[2] H.-Y. Sun, \emph{Mutually unbiased bases: Common states, completion, and extension obstructions}
(2026), \jump{https://arxiv.org/abs/2610.12180v1}{arXiv:2610.12180v1}.\par
[3] M. Farkas, J. Kaniewski and A. Nayak, \emph{Mutually unbiased measurements, Hadamard matrices, and superdense coding}, IEEE Trans.\ Inf.\ Theory \textbf{69} (2023), 3814--3824.
\jump{https://arxiv.org/abs/2204.11886}{arXiv:2204.11886}.\par
[4] N. Erlwein, \emph{One equator, three axes}, v1.6 (2026).
\jump{https://doi.org/10.5281/zenodo.24829337}{doi:10.5281/zenodo.24829337}.\par
[5] W. Chan, \emph{Rigidity, completions and unextendibility of five mutually unbiased bases in $\C^{12}$} (2026).
\jump{https://doi.org/10.5281/zenodo.25255962}{doi:10.5281/zenodo.25255962}.\par
[6] gexi, \emph{Complex Hadamard matrices and mutually unbiased bases: Phase completion, rigidity and classification}, archive v0.1.3 (2026).
\jump{https://doi.org/10.5281/zenodo.25599387}{doi:10.5281/zenodo.25599387}.\par
[7] S. Designolle and M. Farkas, \emph{$k$-fold unbiased measurements
and maximal incompatibility} (2026), \jump{https://arxiv.org/abs/2609.20728}{arXiv:2609.20728}.\par
[8] Z. Buckley and S. Waldron, \emph{Quaternionic MUBs in $\Hh^2$
and their reflection symmetries}, Electron. J. Linear Algebra \textbf{42} (2026), \jump{https://arxiv.org/abs/2509.01859}{arXiv:2509.01859}.\par
[9] A. Te'eni and E. Cohen, \emph{Equivalence of mutually unbiased bases via
orbits: general theory and a $d=4$ case study}, J. Phys. A \textbf{59} (2026), 075302.
\jump{https://doi.org/10.1088/1751-8121/ae4301}{doi:10.1088/1751-8121/ae4301}. \jump{https://arxiv.org/pdf/2508.15412v1\#page=16}{Theorem 4}.\par
[10] S. Waldron, \emph{Tight frames over the quaternions and equiangular
lines} (2020 preprint), \jump{https://arxiv.org/abs/2006.06126}{arXiv:2006.06126}.\par
[11] E. J. King, D. G. Mixon and S. Waldron, \emph{Testing isomorphism
between tuples of subspaces}, Linear Algebra Appl. \textbf{734} (2026), 50--72.
\jump{https://doi.org/10.1016/j.laa.2025.12.021}{doi:10.1016/j.laa.2025.12.021}. \jump{https://arxiv.org/pdf/2105.03448v4\#page=12}{Preprint, Lemma 11}.\par
[12] T. Akita, \emph{On the Euler characteristic of the orbit space of
a proper $\Gamma$-complex}, Osaka J. Math. \textbf{36} (1999), 783--791.
\jump{https://doi.org/10.18910/7063}{doi:10.18910/7063}.\par
[13] B. Gültekin, S. B. Samuel and Z. Gedik, \emph{Generalized numerical
construction of MUBs: a group theoretical investigation}, J. Phys. A: Math. Theor.
\textbf{59} (2026), 365303. \jump{https://doi.org/10.1088/1751-8121/ae99a0}{doi:10.1088/1751-8121/ae99a0}.\par
[14] DFR, \emph{Strong unextendibility of a six-parameter family of five mutually unbiased bases in dimension 12} (2026). \jump{https://doi.org/10.5281/zenodo.25634480}{doi:10.5281/zenodo.25634480}.\par}
\par}

\end{document}